\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage{tikz,fancyhdr}
\usepackage[margin=.92in,top=.96in,bottom=.94in,headheight=15pt]{geometry}
\usepackage[bookmarksnumbered=true]{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{tildewide}{007E}
\pdftrailerid{}
\definecolor{ink}{HTML}{192F42}
\definecolor{sea}{HTML}{00675F}
\definecolor{rust}{HTML}{A14018}
\definecolor{slate}{HTML}{455E70}
\definecolor{mist}{HTML}{DAECEA}
\definecolor{sand}{HTML}{F6E4D8}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,
 pdfauthor={Adam Guetz},
 pdftitle={Recovering standard BCFW diagrams from frozen domino weights},
 pdfsubject={Injectivity and sharp degree bounds at fixed column labels}}
\setlist{nosep,leftmargin=1.7em,topsep=3pt,itemsep=3pt}
\newcommand{\head}[1]{\clearpage\refstepcounter{section}%
\pdfbookmark[1]{\thesection. #1}{s\thesection}%
{\fontsize{18}{22}\selectfont\sffamily\bfseries{\color{sea}\thesection\quad}#1\par}\vspace{3pt}}
\newcommand{\subh}[1]{\par\vspace{3pt}{\large\bfseries\sffamily\color{sea}#1\par}\nopagebreak}
\newcommand{\term}[1]{\textbf{\color{sea}#1}}
\newcommand{\tbl}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
 {\small\sffamily\bfseries\color{sea}Table \thetable.\enspace #2\par}\nopagebreak}
\newcommand{\fig}[2]{\refstepcounter{figure}\label{#1}%
 {\small\color{slate}\sffamily{\bfseries\color{sea}Figure \thefigure.}\enspace #2\par}}
\newtheoremstyle{paper}{5pt}{4pt}{\normalfont}{}{\color{sea}\bfseries}{.}{.45em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}

\newcommand{\wt}{\operatorname{wt}}

\newcommand{\T}{\widetilde R}
\newcommand{\W}{\mathcal W}
\newcommand{\Ft}{F_{\le D}}
\newcommand{\one}{\mathcal F_D}
\newcommand{\lab}{D_{\mathrm{lab}}}
\newcommand{\suppd}{D_{\mathrm{supp}}}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\markers}[1]{%
 \draw[slate,thin] (1,0)--(#1,0);
 \foreach \i in {1,...,#1}{
  \fill[ink] (\i,0) circle (1.3pt);
  \node[below=1pt,font=\scriptsize\sffamily] at (\i,0){\i};}}
\newcommand{\chord}[4]{%
 \draw[#1,line width=1.1pt,line cap=round]
 ({#2+.5},.035) .. controls ({#2+.5},#4) and ({#3+.5},#4) .. ({#3+.5},.035);}
\newcommand{\slide}[2]{%
 \begin{tikzpicture}[x=.645cm,y=.53cm]
 \fill[sand,rounded corners=2pt] ({#1-.25},-.66) rectangle ({#1+1.25},.17);
 \draw[slate,densely dotted] ({#2-.31},-.65) rectangle ({#2+.31},.22);
 \markers{11}
 \chord{ink}{1}{9}{3.75}
 \chord{rust}{#1}{8}{2.35}
 \chord{sea}{6}{8}{1.18}
 \node[font=\sffamily\small,text=rust] at (5.8,3.58) {$(#1,8)$};
 \end{tikzpicture}}
\newcommand{\three}[3]{%
 \begin{tikzpicture}[x=.54cm,y=.59cm]
 \markers9
 \chord{ink}{1}{7}{3.4}
 \chord{sea}{2}{4}{1.5}
 \chord{rust}{#1}{#2}{1.5}
 \node[font=\sffamily\small,text=ink] at (5,3.27) {$(#1,#2)$};
 \node[font=\sffamily\small,text=slate] at (5,-1.03){#3};
 \end{tikzpicture}}
\newcommand{\wrapped}[1]{%
 \begin{tikzpicture}[x=.466cm,y=.497cm]
 \markers{15}
 \chord{ink}{1}{13}{4.1}
 \chord{slate}{3}{12}{3.04}
 \chord{rust}{5}{#1}{2.1}
 \chord{sea}{7}{9}{1.08}
 \chord{sea}{9}{11}{1.08}
 \node[font=\small\sffamily,text=rust] at (10.8,3.34){$(5,#1)$};
 \end{tikzpicture}}
\title{Recovering standard BCFW diagrams from frozen domino weights}
\author{Adam Guetz\\Learned Response Labs}
\date{December 23, 2026}
\makeatletter
\newcommand{\byline}{{\sffamily\color{slate}\textbf{Adam Guetz}\quad
 Learned Response Labs\hfill\@date\par}}
\makeatother
\begin{document}
\color{ink}\raggedbottom
\setlength{\abovedisplayskip}{6.5pt}
\setlength{\belowdisplayskip}{6.5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{5pt}
\pdfbookmark[0]{Recovering standard BCFW diagrams from frozen domino weights}{title}
{\fontsize{22}{25}\selectfont\sffamily\bfseries
Recovering standard BCFW diagrams\\from frozen domino weights\par}
\vspace{3pt}\byline

\medskip
\term{Abstract.}
A standard BCFW diagram indexes a tile of the $m=4$ amplituhedron. Its
frozen domino functions cut out the facets of that tile.
Replace each function by its column multidegree, forget the names of the
functions and discard duplicate weights. Can the diagram still be read off?
We give a constructive inverse with the column labels fixed. For $k\ge3$
chords the sharp degree cutoff, uniform in the number of columns, is
$4(k-1)$. Supplying the occupied columns lowers it to $4(k-2)$.
The inverse uses only weights in which the terminal column occurs at most
once. We characterize all pairs that tie at the smaller cutoff and count
them at each ambient size. When every nonterminal column is occupied, exactly
$6\cdot4^{k-4}$ pairs still tie one step lower, for every $k\ge4$.

\subh{The three missing columns}
Write $(a,d)$ for a chord from the segment between $a$ and $a+1$ to
the segment between $d$ and $d+1$. Consider the following diagrams on
eleven markers. Each has the chords $(1,9)$ and $(6,8)$. One more chord
ends at 8. Its start moves by one segment.

\begin{center}
\slide35\hspace{.46cm}\slide43
\end{center}
\fig{fig:slide}{The shaded pair is the moving start. The dotted box marks
an unused column. Compressing the two diagrams separately makes them identical.}

In both diagrams the degree-four weights are the five four-element
subsets of $\{1,2,9,10,11\}$ and the list $[6,7,8,9]$. None mentions
3, 4 or 5. The occupied set tells us which two of these labels to use.
Without it we have to read a longer weight. The moving chord contributes,
on the left and right respectively,
\[
 [1,2,\mathbf{3},4,9,9,10,11]
 \qquad\text{and}\qquad
 [1,2,4,\mathbf{5},9,9,10,11].
\]
The bold label is unused on the other side. The repeated 9 counts twice.

The example exhibits the only way ambiguity can persist at the smaller
cutoff. All but the last two chords must be a common chain of strict
enclosures. Among the last two, the earlier start can slide while
their common end stays fixed. Counting the possible positions gives
exactly $\binom{n-5}{2k}$ unordered pairs, for $k\ge3$.

\subh{Where the information is}
Among the weights without the terminal column, the largest minimum
identifies the last chord.
A weight with one terminal column can reveal several enclosing chords
at once. These two observations let the inverse bypass a contact weight
whose degree can be twice the sharp cutoff.

\head{The recovery problem}\label{sec:problem}

Use the standard $m=4$ diagrams of \cite[Definitions 7.7--7.8]{EL}.
For $n\ge k+4$, a diagram consists of $k$ chords $(a,d)$ with
$1\le a$, $a+2\le d\le n-2$. Starts are distinct. Two chords
$(a,d),(b,e)$ may not satisfy $a<b<d<e$. When $a$ is a start,
write $E(a)$ for its end. The occupied set $S$ is the union of the
four labels $a,a+1,d,d+1$ of each chord. It excludes the terminal $n$.
A \emph{core} has $S=\{1,\ldots,n-1\}$.

Under independent column scalings a domino function has a weight
$(m_1,\ldots,m_n)$. Record it as a sorted list with label $i$ occurring
$m_i$ times. Its degree is the list length, so one Pl\"ucker coordinate
has degree four. Let $F$ be the \emph{set} of weights of the frozen
dominoes of \cite[Definition 10.4]{EL}. We keep repetitions inside a
list, but a list shared by two functions occurs just once. Put
\[
 \Ft=\{w\in F: |w|\le D\},\qquad
 \one=\{w\in\Ft : m_n(w)\le 1\}.
\]
Each frozen domino vanishes on one facet of the tile indexed by the diagram,
and every facet arises this way (\cite[Theorem 10.7]{EL}, proved in
\cite{Tiles}). So $F$ lists the column degrees of the equations of the
facets, without saying which facet is which.

The input is promised to arise from a diagram. Comparisons keep $n,k$
and every column name fixed. Let $T(k,n)$ be the least nonnegative $D$
for which $\Ft$ distinguishes all such diagrams. A singleton needs
degree zero. Define $\lab(k)=\max_{n\ge k+4}T(k,n)$ and define
$\suppd(k)$ analogously with the observation $(S,\Ft)$.

\begin{theorem}[Sharp recovery]\label{thm:main}
The following cutoffs suffice even if only $\one$ is used. Each is
necessary in the worst case even if all of $\Ft$ is used.
\[
\renewcommand{\arraystretch}{1.17}
\begin{array}{c|cccc}
 k&0&1&2&k\ge3\\ \hline
 \lab(k)&0&4&4&4(k-1)\\
 \suppd(k)&0&0&4&4(k-2)
\end{array}
\]
For $k\ge1$ the support bound is sharp already on cores. If $L$ is a known upper bound
on one plus the number of distinct ends among the strict ancestors of
any chord, either sufficient cutoff can be reduced to its minimum with $4L$.
\end{theorem}

\begin{theorem}[Last collisions]\label{thm:ties}
For $k\ge3$ the number of unordered pairs of distinct diagrams at size
$n$ with equal $F_{\le 4(k-2)}$ is $\binom{n-5}{2k}$, taken as zero
when $n-5<2k$. In particular $T(k,n)=4(k-1)$ exactly for $n\ge2k+5$.
\end{theorem}

\begin{theorem}[Last collisions between cores]\label{thm:cores}
For $k\ge4$ there are exactly $6\cdot4^{k-4}$ unordered pairs of distinct
cores with the same $n$ and equal $F_{\le4(k-3)}$. At $n=2k+4+j$ their
number is the coefficient of $x^j$ in $(1+x)^{2k-7}(1+x+x^2)$. The pairs are
those of Proposition~\ref{prop:wrap}, and equality of $\mathcal F_{4(k-3)}$
already forces them.
\end{theorem}

\term{Scope.} We retain only frozen domino functions as coefficients.
In a common coordinate ring, equal sets of these functions give equal
weight sets. Theorem~\ref{thm:main} would therefore rule out any mutation
sequence preserving these coefficients between distinct diagrams at the
same $n,k$. Appendix C of \cite{Rank} checks six graphs directly.
This deduction uses the proposed inverse and keeps the identification fixed.
It does not address relabeling, a larger ambient frozen set, or equivalence
after forgetting coefficients.

\term{Why the labels matter.} At $n=7$ compare $(1,5),(2,5)$ with
$(2,5),(3,5)$. Only the first supplies $[1,5,6,7]$. Yet the increasing
map from $1,2,3,5,6,7$ to $2,3,4,5,6,7$ carries all six weights of the
first diagram to those of the second. Equality after changing column
names would be a different test.

\head{From a chord to its frozen weights}\label{sec:rules}

A chord $(b,e)$ encloses $(a,d)$ when $b<a$ and $d\le e$. Such
ancestors form a chain. The nearest is the parent. Roots are siblings,
as are children of one parent. Call $a$ \emph{sticky} if $a-1$ is a
start. Its chord then has parent starting at $a-1$ by noncrossing.
A same-end child shares its parent's end. There is at most one such
child. Chords $(a,t),(t,c)$ that are siblings meet head-to-tail.
Subscripts below are starts, independent of the numbering in \cite{EL}.

Write $+$ for multiset sum, $P(x)=[x,x+1]$ and $K(a,d)=P(a)+P(d)$.
In a chain polynomial each split pair contributes both labels across
the two adjacent factors of every term \cite[Definitions 3.5 and 3.9]{EL}.
Counting the labels therefore gives the column weight. In particular
the order and sign of a chain disappear from its weight.

\subh{Continuations}
To form $R_a(e)$ begin with $[n]$ and visit the strict ancestors of
$a$ from nearest to farthest. At $(b,f)$ skip it if $f=e$. Otherwise
add $K(b,f)$ and set $e=f$. An initial $\bot$ skips nothing.
A plain continuation has this weight in either direction.
A modified continuation $\T_a(e)$ equals $R_a(e)$ for nonsticky $a$.
For sticky $a$ it is replaced in its entirety by $[a-1]$, with a
minus sign in the chain. This is the tilde in \cite[Notation 9.3]{EL}.

\tbl{tab:rules}{Frozen rows for $(a,d)$ from Theorem 9.4 and Definition 10.4 of \cite{EL}}
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Row & Weight & Condition\\
\midrule
$\alpha_a$ & $[a+1]+P(d)+R_a(d)$ & $a+1$ is not a start\\
$\beta_a$ & $[a]+P(d)+\T_a(d)$ & neither an end nor a sticky same-end child\\
$\delta_a$ & $P(a)+[d]+\T_a(\bot)$ & no same-end child\\
$\epsilon_a$ & $K(a,d)$ & no same-end child\\
\midrule
$\gamma_a$ & $\T_a(\bot)+P(a)+P(d)+P(c)+R_d(c)$ & $(d,c)$ is a right sibling\\
$\gamma_a$ & $\T_b(\bot)+P(b)+P(a)+P(d)+R_a(d)$ & nonsticky same-end child of $(b,d)$\\
$\gamma_a$ & $\T_{a-1}(\bot)+[a-1,a,a+1]$ & sticky same-end child of $(a-1,d)$\\
$\gamma_a$ & $P(a)+[d+1]+\T_a(\bot)$ & ordinary: none of these three\\
\bottomrule
\end{tabular}
\end{center}
The beta exception in Remark 10.5 of \cite{EL} identifies two mutable
appearances. Neither enters $F$. Every gamma is frozen, and exactly one
gamma row applies to each chord. In the first two, the contact cases,
the chain has the form
\[
 \langle n\,\widetilde{\nwarrow}_a\ a\ (a+1)
       \mid t\ (t+1)\mid c\ (c+1)\,\nearrow_t n\rangle ,
\]
where the arrows stand for the continuations above. Its weight is
\begin{equation}\label{eq:G}
 G(a,t,c)=\T_a(\bot)+P(a)+P(t)+P(c)+R_t(c).
\end{equation}
For siblings $(a,t),(t,c)$ this is $\wt(\gamma_a)$. For $(a,c)$ with
a nonsticky same-end child $(t,c)$ it is $\wt(\gamma_t)$. The first
pair cannot be the end of an ancestor of $a$. The last pair skips the initial
ancestors ending at $c$. A same-end child has no right sibling at its end.

The tilde matters in the last row. For example, $(1,5),(2,4)$ at $n=7$
gives $\gamma_2=-\Delta_{2351}=\Delta_{1235}$. A plain continuation
would incorrectly multiply it by $\Delta_{2567}$.

\head{Reading a weight from the middle}\label{sec:middle}

For a list $w$ remove its $r$ copies of $n$ to obtain $v$.
Use one-based positions and put $m=\lceil |v|/2\rceil$, the lower median.
A test requiring a position outside the list fails. For $r=1$ the
\emph{middle triple} is $(v_{m-1},v_m,v_{m+1})$.

\tbl{tab:middle}{All middle triples with one terminal label}
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Middle triple & Remaining continuation\\
\midrule
$\alpha_a$ & $(a+1,d,d+1)$ & $R_a(d)$\\
Nonsticky $\beta_a$ & $(a,d,d+1)$ & $R_a(d)$\\
Nonsticky $\delta_a$ & $(a,a+1,d)$ & $R_a(\bot)$\\
Ordinary nonsticky $\gamma_a$ & $(a,a+1,d+1)$ & $R_a(\bot)$\\
Sticky same-end $\gamma_{p+1}$, $p$ nonsticky & $(p,p+1,p+2)$ & $R_p(\bot)$\\
$G(a,t,c)$, $a$ sticky & $(a+1,t,t+1)$ & see below\\
\bottomrule
\end{tabular}
\end{center}
In the first five rows the continuation contributes two labels on
either side per selected ancestor and one terminal. Nesting and the
initial skip put the low labels weakly below the triple and the high
labels weakly above it. For \eqref{eq:G} with $a$ sticky the initial
list is $[a-1,a,a+1,t,t+1,c,c+1]$ before adding the right continuation.
The same argument applies. Equal labels do not move the middle values.

\begin{lemma}[Reading enclosing chords]\label{lem:blocks}
Delete the terminal and the middle triple. In each remaining half group
adjacent entries into pairs. Match low pairs from largest to smallest
with high pairs from smallest to largest. This gives actual chords,
subject to the following correction made \emph{before} pairing.
If the two largest low entries coincide, the low list ends in
$h,h,h+1,h+1$. Remove one $P(h)$ and the smallest high pair.
\end{lemma}
\begin{proof}
In a plain continuation the selected starts decrease and selected ends
increase strictly going outwards. Their consecutive pairs therefore
sort in this order, allowing ties at pair boundaries. The largest low
entry is unique. In the last row the extra pairs are $P(h)$ and $P(c)$
for $h=a-1$. The chord at $h$ has end at least $c$. At equality it is
skipped on the right, so the extra pairs restore that chord. Otherwise
the right tail selects it, after skipping $(a,c)$ in the child case.
This duplicates $P(h)$ and leaves $P(c)$ as the innermost high pair.
The indicated deletion gives exactly the plain blocks.
\end{proof}

\term{A repeated pair.} For $(1,7),(2,4),(4,6)$ at $n=9$ the weight of
$\gamma_2$ splits into
\[
 \underbrace{\color{sea}1,1,2,2}_{\text{low}}
 \quad\big|\quad\underbrace{\color{rust}3,4,5}_{\text{middle}}
 \quad\big|\quad\underbrace{\color{sea}6,7,7,8}_{\text{high}}
 \quad\big|\quad\underbrace{9}_{\text{terminal}} .
\]
Remove one $[1,2]$ and $[6,7]$. The remaining pairs give $(1,7)$.
The apparent end 6 belongs to the right sibling at 4. Treating it
as an enclosing end at 1 would produce a false chord.

\head{When an alpha looks like a gamma}\label{sec:contact}

Take the outermost chord $(u,t)$ ending at $t$. A start at $t-1$
would cross it. Any intervening chord starting strictly inside $(u,t)$
ends at or before $t$. Thus a chord starting at $t$ is a nonsticky
right sibling of $(u,t)$, including when both are roots.

For this section and the next use the full set $F$. Define a set of
\emph{whole} weights by the four-entry test
\begin{equation}\label{eq:window}
 \W(a,t,c)=\{w\in F:r\in\{1,2\},\
 (v_{m-1},v_m,v_{m+1},v_{m+2})=(a+1,t,t+1,c)\}.
\end{equation}
For either row of \eqref{eq:G} these are exactly the four entries read
off the three central pairs. Each added block contributes two low and
two high entries. Only \eqref{eq:G} can supply two terminals.
When it supplies just one, its first start is sticky.

\subh{The ambiguity}
If $u$ is nonsticky a sibling match needs two terminals. If $u$ is
sticky, let $h=u-1$ and $C=E(h)>t$ by outermost choice.
For a prospective right end $c\le C$, an alpha passing
\eqref{eq:window} at $(u,t,c)$ must be $\alpha_u$ by Table~\ref{tab:middle}.
Its nearest selected block is $K(h,C)$, forcing $c=C$. In fact
\begin{equation}\label{eq:apparent}
 w_{\alpha}=[u+1]+P(t)+K(h,C)+R_h(C)
\end{equation}
is both the weight of this alpha and, if $(t,C)$ exists, the weight
$G(u,t,C)$ of $\gamma_u$. Indeed the right tail skips $(h,C)$, while
the modified left tail is just $[h]$. The list $w_{\alpha}$ alone
cannot tell us whether both appearances supplied it.

\begin{center}
\three57{no contact}\hspace{.24cm}
\three46{shorter end}\hspace{.24cm}
\three47{shared end}
\end{center}
\fig{fig:contact}{All three diagrams contain $(1,7),(2,4)$ and the
same frozen $\alpha_2$ weight $[1,2,3,4,5,7,8,9]$. Only on the right does
$\gamma_2$ also supply it. There $\gamma_4$ gives $[1,2,4,5,7,8,9,9]$.}

\subh{A test that starts from the list}
Look for a one-terminal weight whose seven entries centered at $m$ are
\begin{equation}\label{eq:seven}
 (h,u,u+1,t,t+1,C,C+1),\qquad
 u=h+1,\quad t\ge u+2,\quad C\ge t+2 .
\end{equation}
Every imitation just described has this form. No prefix of the diagram
is supplied to the following test.

\term{Across two diagrams.} Suppose an alpha in one diagram has
the same weight as a sibling gamma in another. The alpha must have
a block, since the gamma has degree at least eight. Its nearest
selected start pair gives distinct entries just before the triple.
By Lemma~\ref{lem:blocks} this excludes a duplicated start pair in
the gamma. Its enclosing end must therefore equal the right sibling's
end. The common list has \eqref{eq:seven}, and the alpha's middle
triple forces the same $(u,t)$ in the first diagram.

\head{The child resolves the contact}\label{sec:signed}

\begin{lemma}[Contact disambiguation]\label{lem:contact}
For every match of \eqref{eq:seven}, $(h,C)$ is a chord. The chord
$(u,t)$ is present exactly when $K(h,t)\in F$. Once that test passes,
$\W(h,t,C)$ is empty unless $(t,C)$ is present, in which case its
only element is the full weight of $\gamma_t$. For $t+2\le c<C$,
$\W(u,t,c)$ likewise detects $(t,c)$ and returns the weight of $\gamma_u$.
\end{lemma}
\begin{proof}
In \eqref{eq:seven} the two low entries closest to the middle triple
are distinct. Lemma~\ref{lem:blocks} reads $(h,C)$ with no correction.
Among the terminal-free rows of Table~\ref{tab:zero}, only
an epsilon at $h$ or a sticky beta at $u$
could supply $K(h,t)$, since the other rows have third entry at most $u+1$.
The epsilon would end at $C$. Conversely a start at $u$ ending at $t$
gives that beta. Its end differs from $C$, and no earlier chord can end
at $u$ because it would cross $(h,C)$.

With $(u,t)$ confirmed, any start at $t$ is a direct child of $(h,C)$.
The child at end $C$ supplies $G(h,t,C)$. For the converse, in
$\W(h,t,C)$ a noncontact triple would require either $\alpha_h$ with
end $t$ or a nonsticky start at $h+1$. Neither is possible. Of the two
rows of \eqref{eq:G}, the sibling row would require $E(h)=t$. This leaves
just the child's gamma. In $\W(u,t,c)$ for $c<C$ the analogous
nonsticky start at $u+1$ is impossible, $\alpha_u$ has fourth entry $C$,
and the child row would require $E(u)=c$. Only the sibling row remains.
The starts specify the rows uniquely, at any nesting depth.
\end{proof}

\term{Why confirm the left chord?} At $n=9$, both
$(1,7),(2,5),(5,7)$ and $(1,7),(3,5),(5,7)$ supply
$[1,2,3,5,6,7,8,9]$ and $[1,2,5,6,7,8,9,9]$. In the latter the first
list comes from $\beta_3$. Only the former supplies $K(1,5)$.

\subh{Even the signed chain can be recovered}
After both tests succeed the seven-entry match must be $w_{\alpha}$ of
\eqref{eq:apparent}, even if $\alpha_u$ is mutable. Table~\ref{tab:middle}
leaves only that alpha or $\gamma_u$. Write $w_{\gamma}$ for the unique child
weight and $J=P(h)+P(t)+P(C)$. Subtract with multiplicity to obtain
\[
\rho=w_{\alpha}-J-[u+1]=R_h(C),\qquad \lambda=w_{\gamma}-J-\rho=\T_h(\bot).
\]
For a plain tail delete $n$ and match the pairs as in
Lemma~\ref{lem:blocks}. On the right read $(b+1,b,d,d+1)$ for
each $(b,d)$ nearest first, then append $n$. On the left start with $n$
and read $(d,d+1,b+1,b)$ farthest first. If $\lambda=[h-1]$, use that
single label instead and a minus sign. Otherwise the sign is positive.
Between the two tails put $(h,u,t,t+1,C,C+1)$. This is the order and
the sign of \cite[Notation 9.3 and Theorem 9.4]{EL}.

\term{Two boundary checks.} For $(1,7),(2,7),(3,5),(5,7)$ at $n=9$,
$w_{\alpha}=[2,3,4,5,6,7,8,9]$ and $w_{\gamma}=[1,2,3,5,6,7,8,9]$.
Subtraction gives $\rho=[9]$ and $\lambda=[1]$, hence the negative sign.
Requiring two terminal labels would miss this case.

For $(1,9),(2,4),(4,9),(5,7),(7,9)$ at $n=11$ there are nested contacts
at 4 and 7. At 7 the right tail skips both ancestors ending at 9.
The left tail keeps one. The recovered order is
$(11,9,10,2,1,4,5,7,8,9,10,11)$ with positive sign.

\head{Short observations and the last chord}\label{sec:short}

Testing directly for a long gamma can be expensive. At $n=2k+4$ take
$(i,n-1-i)$ for $1\le i\le k-2$ and finish with
$(k,k+2),(k+2,k+4)$. In \eqref{eq:G} both tails contain every outer
chord, so this sibling test asks for degree $8(k-1)$. For $k\ge3$ a shared-end
child test can cost $8(k-2)$, since the earlier sibling and the
common parent contribute to neither tail. To attain it put $h=k-1$,
$t=h+3$, $C=h+5$, $n=C+k-1$. Enclose $(h,C),(h+1,t),(t,C)$ with
$(i,n-1-i)$ for $1\le i\le k-3$. Each tail of $\gamma_t$ uses
$k-3$ blocks. In particular, failing to
see a child weight in a truncated set need not mean the child is absent.

From now on use only $\one$. We explain how to find the contact by
other means. Unless $k\le1$ the cutoff is at least four.
For zero-terminal weights there are just the following possibilities.

\tbl{tab:zero}{Lists without $n$, subject to the frozen conditions of Table~\ref{tab:rules}}
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{}}
\toprule
Source & Whole list\\
\midrule
$\epsilon_a$ & $K(a,d)$\\
Sticky different-end $\beta_a$ & $[a-1,a,d,d+1]$\\
Sticky $\delta_a$ & $[a-1,a,a+1,d]$\\
Ordinary sticky $\gamma_a$ & $[a-1,a,a+1,d+1]$\\
Sticky same-end $\gamma_a$ with sticky parent & $[a-2,a-1,a,a+1]$\\
\bottomrule
\end{tabular}
\end{center}

Let $Z_p$ mean that some list without $n$ has minimum $p$, and set
\[
 U_p=\{e:K(p,e)\in\one\}.
\]
Here and below a candidate end $e$ of $p$ satisfies $p+2\le e\le n-2$.
Every minimum in Table~\ref{tab:zero} is a start. Each $e\in U_p$
satisfies $e\le E(p)$, by containment in the sticky rows. When
$\epsilon_p$ is frozen, $\max U_p=E(p)$.

\begin{lemma}[Last start]\label{lem:last}
For a nonempty diagram at cutoff at least four,
$y=\max\{p:Z_p\}$ is the last start and $U_y=\{E(y)\}$.
\end{lemma}
\begin{proof}
The last chord has no child, so its epsilon is frozen. Any other row
with that minimum would need a later start.
\end{proof}

\subh{The other two lookups}
For a one-terminal list with middle triple $(x,b,c)$ insert $(b,c)$ in
$M_x$. Whenever Lemma~\ref{lem:blocks} yields a chord $(p,e)$ store
$B_p=e$. All entries for the same $p$ agree. An empty $M_x$ or a
missing $B_p$ is allowed. Only the availability arguments below
justify a deduction from an unsuccessful lookup.

\term{Figure~\ref{fig:slide} revisited.} At degree four,
$U_1=\{9\}$ and $U_6=\{8\}$ on both sides. The largest minimum
recovers $(6,8)$ before we have decided anything about the moving
chord. Its beta at degree eight has middle triple $(3,8,9)$ or $(4,8,9)$
and a single block $(1,9)$.

\head{Does a chord begin at the contact?}\label{sec:presence}

Suppose an earlier chord ends at $t$. We now work at the smaller
cutoff $D=\min(\suppd(k),4L)$, without using the occupied set. If no
chain bound is supplied take $L=k$. The same arguments work with a
larger cutoff. For $x\ge t$ the earlier chord cannot be an ancestor.
Two positive tests are therefore available.

\begin{itemize}
\item If $x$ has a child and $\alpha_x$ is frozen, its continuation
selects at most $k-3$ blocks. The earlier chord, $x$ and the child
are all excluded.
\item If $x+1$ is a sticky same-end child of $x$, its gamma is available
by the same count. It has degree four if $x$ is sticky, and otherwise
uses just the plain continuation above $x$.
\end{itemize}
Both bounds also fit $4L$. The cases requiring three chords are vacuous
when $k=2$.

Call $x$ marked if $Z_x$ holds or if $(x+1,z)\in M_x$ for some $z$.
Write $H_x$ for this condition. Compute Boolean values downwards from
$I_{n+1}=\mathrm{false}$ by
\begin{equation}\label{eq:look}
 I_x=H_x\ \lor\ \bigl(M_{x+1}\ne\varnothing\ \land\ \neg I_{x+1}\bigr).
\end{equation}

\begin{lemma}[Presence]\label{lem:present}
For $x\ge t$ with $x-1$ absent as a start, $I_x$ is true exactly when
$x$ is a start. This decides $t$ because a start at $t-1$ is impossible.
\end{lemma}
\begin{proof}
Use descending induction. A mark forces $x$ by Tables~\ref{tab:middle}
and~\ref{tab:zero} since $x-1$ is absent. If $x$ too is absent, every
triple beginning at $x+1$ forces that start. Induction then gives
$I_{x+1}$ true whenever $M_{x+1}$ is nonempty. Thus $I_x$ is false.

Suppose instead that $x$ is present but unmarked. Its epsilon is missing,
so it has a same-end child. A sticky different-end child would give
$Z_x$ by beta. A sticky same-end child would give the available triple
$(x,x+1,x+2)$. Hence $x+1$ is absent, the same-end child starts at
least at $x+2$, and $E(x)\ge x+4$.

The available $\alpha_x$ is the only possible source of a triple starting
at $x+1$, since $x$ is nonsticky. Its second entry $E(x)$ is too large
to mark $x+1$. We cannot use the induction hypothesis at $x+1$,
whose predecessor is present. But if $M_{x+2}$ is nonempty it forces
a start at $x+2$ with predecessor absent. Induction there gives $I_{x+2}$
true. In either case $I_{x+1}$ is false, and \eqref{eq:look} gives
$I_x$ true.
\end{proof}

\term{Example.} At $n=13$ take $(1,11),(3,5),(5,11),(7,11),(9,11)$.
At degree 12 the positions 5 through 8 are unmarked but $M_6$ through
$M_9$ are nonempty. The last epsilon marks 9. Reading from right to
left gives the following values, with 1 for true.
\[
\begin{array}{r|ccccc}
 x&5&6&7&8&9\\\hline
 H_x&0&0&0&0&1\\
 I_x&\mathbf{1}&0&1&0&1
\end{array}
\]
The earlier end at 5 makes the bold entry a valid test. No such
interpretation is needed at 6 or 8.

\head{Which end belongs to the contact?}\label{sec:end}

When $I_t$ is true, set $p=t$ and apply these rules in order. Each
increment follows a sticky same-end child. Thus $E(p)=E(t)$ throughout.

\begin{enumerate}
\item If $B_p$ is known, return it.
\item If $M_{p+1}\ne\varnothing$, return $\max\{b:(b,c)\in M_{p+1}\}$.
\item At $p=t$ test $(p+1,p+2)\in M_p$. At $p>t$ test
$[p-1,p,p+1,p+2]\in\one$. On success increase $p$ by one and restart.
\item Otherwise return $\max U_p$.
\end{enumerate}

\begin{lemma}[End]\label{lem:end}
The procedure terminates and returns $E(t)$ at the cutoff of
Section~\ref{sec:presence}.
\end{lemma}
\begin{proof}
Step 1 uses Lemma~\ref{lem:blocks}. At step 2 a triple beginning with
$p+1$ cannot come from a nonsticky start there, since $p$ is present.
It is either from $\alpha_p$ or from \eqref{eq:G} with sticky first
start $p$. Alpha and the sibling row give $E(p)$. The child row
gives a smaller start. We must show it cannot be taken alone.

If there is a nonsticky same-end child and $p+1$ is absent, $\alpha_p$
is available and supplies the larger value. If $p+1$ is present, its
end is strictly smaller than $E(p)$ since only one direct child can
share the end. Follow consecutive starts from $p$ down to the last one
$q$. Each is a child of the preceding chord. The frozen $\alpha_q$
selects $(p,E(p))$, since every intervening end is smaller. Both the
earlier chord ending at $t$ and the nonsticky same-end child of $p$
lie outside this ancestry. Hence the alpha has at most $k-3$ blocks
and step 1 has already returned.

A sticky same-end child supplies precisely the gamma marker tested in
step 3. It suppresses $\alpha_p$. At $p=t$ the start is nonsticky.
At $p>t$ the chord already shares its own parent's end and has no
head-to-tail sibling to its right. Thus step 2 cannot return a smaller
value in the sticky same-end case either.

If $E(p)>p+2$, the markers are exclusive. At $p=t$, start $p-1$ is
absent, beta has too large a gap, and delta and ordinary gamma have a
last entry too large for the triple. At $p>t$ an epsilon at $p-1$ or
a sticky beta, delta or ordinary gamma at $p$ retains a label at least
$E(p)$. See Tables~\ref{tab:middle} and~\ref{tab:zero}.

If $E(p)=p+2$ there is no child. With a same-end parent, $\alpha_p$
skips that parent, so it fits the cutoff and step 2 has returned.
Otherwise $p=t$ and a delta could imitate the marker. But it has
the same blocks as $\alpha_p$, so seeing it would already give step 2.
No false increment occurs. At step 4 a same-end child of either kind
has been excluded, so epsilon supplies the true maximum. Each increment
increases the start and follows a genuine chord.
\end{proof}

\term{Two increments.} At $n=9$ take $(1,3),(3,7),(4,7),(5,7)$.
Starting at $p=3$ the triple $(3,4,5)$ advances the search to 4.
There the entire terminal-free weight $[3,4,5,6]$ advances it to 5.
The pair $(7,8)\in M_6$ returns 7. Taking $\max U_3=5$ at the
outset would have returned the wrong end.

\head{Assembling the inverse}\label{sec:assembly}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:main}]
The empty diagram needs no data. With one chord and known support, the
first and third occupied labels give the start and end. Otherwise
take $D=\lab(k)$ or $\suppd(k)$ as displayed in the theorem, capped
at $4L$ if available. Find $(y,d)$, the last chord, by
Lemma~\ref{lem:last}. Scan $s=1,\ldots,y-1$ in order, keeping the
earlier starts and their decoded ends.

\term{Preceding start.} If $p=s-1$ is present with end $C$, reject
$s$ when $C<s+2$. For $s+2\le c<C$, $K(p,c)\in\one$ is equivalent
to a sticky beta at $s$. Epsilon at $p$ would end at $C$, and the
other zero-terminal rows have third entry at most $s+1$. A start at
$s$ cannot be an earlier end, by noncrossing.

For $c=C$ use the gamma marker of step 3 in Section~\ref{sec:end},
choosing the triple when $p$ is nonsticky and the whole list when it
is sticky. The exclusions there apply since $C\ge p+3$. The child
$s$ and the later start $y$ leave at most $k-3$ ancestors of $p$, so
the gamma is available whenever the child exists.

\term{Earlier end.} If an earlier chord ends at $s$, apply
Lemmas~\ref{lem:present} and~\ref{lem:end}. This case cannot coincide
with a preceding start.

\term{Free position.} Otherwise a pair $(c,c+1)\in M_s$ with $c\ge s+2$
can only be beta at $s$. Rows with consecutive first two entries have
too small a gap, and alpha or a sticky contact would require $s-1$.
This beta is frozen for every start here. Since $y$ is later, it
uses at most $k-2$ blocks. Its degree is at most $4(k-1)$ and $4L$.
This completes the scan without supplied support.

\term{The one possible omission.} At the smaller cutoff a free beta
can be missing only at the penultimate start, after exactly $k-2$
chords have been decoded. It must select all of them. Their ends
decrease strictly and exceed the new end. Hence none can cover the
new start $s$ by an end pair or by a start pair, since $s-1$ is absent.
Conversely no later chord can cover $s$. Thus if no beta is found, reject $s$ until $k-2$ chords have been
read. At that point accept it precisely when $s\in S$ and the prefix
does not cover it.

If $y>s+1$, the only possible terminal-free list with minimum $s$ is
its epsilon. Read its end if present. Otherwise $y$ is its same-end
child, giving end $d$. For $y=s+1$ take $\max(\{d\}\cup U_s)$.
Containment gives $E(s)\ge d$, and a strictly larger end supplies
epsilon. Append $(y,d)$ to finish. Every weight whose availability
was required uses at most one plain continuation, with at most $L-1$
blocks.
\end{proof}

\term{If $k$ is unknown.} With the full set, $F=\varnothing$ detects
the empty diagram. Otherwise run the scan without truncation or the
support shortcut. No step in that scan requires the chord count.

\head{The inverse on one example}\label{sec:example}

Return to the two diagrams of Figure~\ref{fig:slide}, with $n=11$ and
$k=3$. Write $x$ for the moving start, so $x=3$ on the left and $x=4$ on
the right. The chords are $(1,9)$, $(x,8)$ and $(6,8)$.

\tbl{tab:example}{Every frozen weight of the two diagrams}
\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llr@{\qquad\qquad}llr@{}}
\toprule
Row & Weight & Degree & Row & Weight & Degree\\
\midrule
$\alpha_1$ & $[2,9,10,11]$ & 4 & $\alpha_x$ & $[1,2,x+1,8,9,9,10,11]$ & 8\\
$\beta_1$ & $[1,9,10,11]$ & 4 & $\beta_x$ & $[1,2,x,8,9,9,10,11]$ & 8\\
$\gamma_1$ & $[1,2,10,11]$ & 4 & $\gamma_x$ & $[1,2,x,x+1,9,9,10,11]$ & 8\\
$\delta_1$ & $[1,2,9,11]$ & 4 & $\alpha_6$ & $[1,2,7,8,9,9,10,11]$ & 8\\
$\epsilon_1$ & $[1,2,9,10]$ & 4 & $\beta_6$ & $[1,2,6,8,9,9,10,11]$ & 8\\
$\epsilon_6$ & $[6,7,8,9]$ & 4 & $\delta_6$ & $[1,2,x,x+1,6,7,8,8,9,9,10,11]$ & 12\\
 & & & $\gamma_6$ & $[1,1,2,2,x,x+1,6,7,8,9,9,9,10,10,11,11]$ & 16\\
\bottomrule
\end{tabular}
\end{center}
The chord at $x$ has the same-end child $(6,8)$, so its delta and epsilon
are missing. The inverse receives the weights without the row names.

\subh{Reading the diagram at degree eight}
The bound $4(k-1)$ is eight, and no support is supplied. The lists without
11 are $[1,2,9,10]$ and $[6,7,8,9]$. Their largest minimum is 6 and
$U_6=\{8\}$, so the last chord is $(6,8)$. The scan then runs through the
earlier positions.

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}cp{2.72in}p{2.72in}@{}}
\toprule
$s$ & Left, $x=3$ & Right, $x=4$\\
\midrule
1 & Free. $(9,10)\in M_1$ gives $(1,9)$. & The same.\\
2 & Follows the start 1. No $K(1,c)$ with $4\le c\le8$ and no $(2,3)$ in $M_1$. Reject. & The same.\\
3 & Free. $(8,9)\in M_3$ gives $(3,8)$. & Free. $M_3=\varnothing$. Reject.\\
4 & Follows the start 3. No $K(3,c)$ with $c=6,7$ and no $(4,5)$ in $M_3$. Reject. & Free. $(8,9)\in M_4$ gives $(4,8)$.\\
5 & Free. $M_5=\varnothing$. Reject. & Follows the start 4. No $K(4,7)$ and no $(5,6)$ in $M_4$. Reject.\\
\bottomrule
\end{tabular}
\end{center}
On the left $(8,9)$ also lies in $M_4$, because of $\alpha_3$. At a free
position it would mean a chord starting at 4. The scan is not misled, since
it already knows that 3 is a start and applies the other test.

\subh{Reading it at degree four}
Now supply the occupied set. The cutoff $4(k-2)$ is four, so every weight
containing $x$ is out of reach. The scan reads $(1,9)$ and rejects start 2.
One chord has been read, which is $k-2$. The first occupied column that
$(1,9)$ does not cover is 3 on the left and 4 on the right, so that is the
next start. It contributes no terminal-free minimum. The last chord
$(6,8)$ therefore gives the moving end 8 in both diagrams.

\head{All pairs at the last ambiguous degree}\label{sec:classification}

For an enclosing chain $A$ let $B(A)=[n]+\sum_{(a,c)\in A}K(a,c)$.
This notation is distinct from the single end $B_p$ read from a block.

\begin{prop}[Sliding a start]\label{prop:slide}
Fix $k\ge3$ and $b=k-2$. Two different diagrams have identical
$F_{\le 4(k-2)}$ exactly when, in some order, they are
\[
 A\cup\{(x,d),(y,d)\},\qquad A\cup\{(x',d),(y,d)\},
 \qquad A=\{(a_i,c_i):1\le i\le b\},
\]
where
\begin{equation}\label{eq:gaps}
 1\le a_1<\cdots<a_b,\quad a_b+2\le x<x',\quad
 x'+2\le y,\quad y+2\le d<c_b<\cdots<c_1\le n-2.
\end{equation}
\end{prop}
\begin{proof}
At this cutoff the scan of Section~\ref{sec:assembly} recovers the last
chord and the common first $k-2$ chords without support. If the
penultimate start coincided, its end could also be recovered. Even the
last two cases using $U_s$ require no support once $s$ is given.

Write $x<x'$ for the two penultimate starts. At $x$ the preceding-start
and earlier-end decisions would both be conclusive. Hence $x$ is free
and its beta too long. All $b$ earlier chords strictly enclose it with
distinct larger ends. No terminal-free weight can have minimum $x$,
since that would force a start there in both diagrams. Its epsilon is
therefore missing and it shares the last chord's end $d$. The same
minimum argument forces $x'$ to share $d$. Neither start can be $y-1$,
since the sticky delta at $y$ would give that minimum. These are exactly
the gaps in \eqref{eq:gaps}.

Conversely, all outer appearances agree. At the moving start only
alpha, beta and ordinary gamma are frozen. Each adds three labels to
$B(A)$. At $y$ the alpha and beta skip the moving chord and have the
same degree $4(k-1)$. Delta includes it and has degree $4k$, while
the same-end gamma has degree $8(k-1)$. Only the common $\epsilon_y$
is shorter among these inner weights. At degree $4(k-1)$ the ordinary
gammas $B(A)+P(x)+[d+1]$ and $B(A)+P(x')+[d+1]$ separate the sets.
The labels $x$ and $x'+1$ respectively are unused on the opposite side.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ties}]
Order the $2k$ positions in \eqref{eq:gaps}. Subtract one cumulatively
after each required extra gap, between $a_b$ and $x$, $x'$ and $y$,
and $y$ and $d$. This gives a bijection with the $2k$-subsets of
$\{1,\ldots,n-5\}$. The order $x<x'$ counts each pair once. A tie exists
exactly for $n\ge2k+5$. All weights have degree divisible by four,
so the upper bound already obtained gives the claimed threshold.
\end{proof}

\term{The first possible size.} At $n=2k+5$ there is just one pair.
Take $a_i=i$, $c_i=n-1-i$, $x=k$, $x'=k+1$, $y=k+3$ and $d=k+5$.
These are two placements of one core. Their single unused nonterminal
columns are $k+2$ and $k$, respectively. The case $k=3$ is exactly
Figure~\ref{fig:slide}.

\head{What degree four forgets on cores}\label{sec:six}

\term{Supplying $S$ amounts to working on a core.}
For $k\ge1$ the full weight set reveals $S$. Every gamma includes its start pair.
At each end the innermost chord has a frozen epsilon. No rule introduces
a nonterminal label outside $S$. Removing unoccupied labels in order
while keeping $n$ preserves every pair, all equalities and the order of
the endpoints. It also preserves consecutive starts, since a start
already occupies its successor. Thus it transports all weights without
changing their degrees.

Even when all columns except $n$ are occupied, four chords suffice
to hide an end assignment. Choose $s\in\{7,8,9\}$, set $z=s+2$,
take $q\in\{z+1,z+2\}$ and put $n=q+2$. Compare the two diagrams
\[
 X=((1,q),(3,7),(5,7),(s,z)),\qquad
 Y=((1,q),(3,z),(5,7),(s,z)).
\]
Both occupy every nonterminal label. The chord at 3 has a same-end
child in each, at 5 in $X$ and at $s$ in $Y$.
Its delta and epsilon are therefore absent. All starts are nonsticky.
Apart from the two inner epsilons, every frozen inner row uses at least
one outer block. The degree-four observation on both sides is exactly
\[
 \binom{\{1,2,q,q+1,n\}}{4}
       \ \cup\ \{K(5,7),K(s,z)\},
\]
where subsets are written as sorted lists. The first five weights are
the root's. The seven weights together miss exactly the labels 3 and 4.

\tbl{tab:six}{The six ambiguous core pairs at four chords and their first separating betas}
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}rrrccll@{}}
\toprule
$n$ & $s$ & $q$ & Start & Ends & Only in $X$ & Only in $Y$\\
\midrule
12 & 7 & 10 & 3 & $7,9$ & $[1,2,3,7,8,10,11,12]$ & $[1,2,3,9,10,10,11,12]$\\
13 & 7 & 11 & 3 & $7,9$ & $[1,2,3,7,8,11,12,13]$ & $[1,2,3,9,10,11,12,13]$\\
13 & 8 & 11 & 3 & $7,10$ & $[1,2,3,7,8,11,12,13]$ & $[1,2,3,10,11,11,12,13]$\\
14 & 8 & 12 & 3 & $7,10$ & $[1,2,3,7,8,12,13,14]$ & $[1,2,3,10,11,12,13,14]$\\
14 & 9 & 12 & 3 & $7,11$ & $[1,2,3,7,8,12,13,14]$ & $[1,2,3,11,12,12,13,14]$\\
15 & 9 & 13 & 3 & $7,11$ & $[1,2,3,7,8,13,14,15]$ & $[1,2,3,11,12,13,14,15]$\\
\bottomrule
\end{tabular}
\end{center}

\subh{One question separates all six pairs}
With the full weights, the increasing scan first accepts $(1,q)$ and
rejects start 2 on both sides. At the free position 3 the candidate
ends 5 and 6 fail. The first different answer is to the question
\[
 [1,2,3,7,8,n-2,n-1,n]\in F\,?
\]
Only beta at 3 can give the triple $(3,7,8)$ here. The answer is yes
for $X$ and no for $Y$. On either side the middle triple
$(3,c,c+1)$ reads the correct end. The repeated 10 in the first row
for $Y$ comes from the end pair $[9,10]$ meeting $[10,11]$.

These six pairs exhaust the degree-four ties for four-chord cores
by Theorem~\ref{thm:cores}. The single membership
test is specific to these pairs. Already at five chords, a pair of
cores can agree on every weight through degree eight.

\head{Sharpness with the occupied set given}\label{sec:wrap}

\begin{prop}[Enclosing the six pairs]\label{prop:wrap}
For each $k\ge4$ there are at least $6\cdot4^{k-4}$ distinct unordered
pairs of full-support cores whose first separating degree is $4(k-2)$.
In each pair the two diagrams have the same $n$.
\end{prop}
\begin{proof}
Start from any row of Table~\ref{tab:six}. Independently at each step
choose $g,e\in\{1,2\}$, shift each old chord right by $g$ and add a
new root $(1,n'-2)$, where $n'=n+g+e$. The starts of the new and
old roots differ by $g$ and their ends by $e$. Thus the old root is
strictly enclosed and no hole opens in the support.

Let $A$ consist of the $k-3$ common outer chords, including the original
root. All outer frozen rows agree. Indeed, none has a right sibling,
the outer ends are strictly decreasing, and the innermost root is
followed after a gap of two by the first inner start $x$. A step with
$g=1$ makes an old root sticky, but does so on both sides.

All three inner starts remain nonsticky. Their ends lie strictly below
every outer end. The chord at $x$ still has a same-end child and the
other two have the same frozen epsilons as before, translated. Every
other frozen inner row has at least one plain continuation through
all $k-3$ outer blocks. This holds for both rows of \eqref{eq:G} since
the first start in either configuration is inner and nonsticky.
Hence no difference is possible below $4(k-2)$.

At that degree $\beta_x$ gives $B(A)+[x]+P(d)$, where $d$ is its end.
The middle triple $(x,d,d+1)$ forces this beta because $x-1$ is absent
and $d\ge x+2$. The ends differ. Removing successive outer roots
recovers their gaps and the initial pair, so the construction counts
each pair once.
\end{proof}

\subh{The five-chord example and its extensions}
With the first row and $(g,e)=(2,1)$ at each step, put $r=k-4$,
$n=12+3r$ and $x=3+2r$. Take
\[
 \{(1+2i,n-2-i):0\le i\le r\}
 \ \cup\ \{(x,d),(x+2,x+4),(x+4,x+6)\},\qquad d=x+4,\ x+6.
\]
At $r=1$ the two beta weights are
$[1,2,3,4,5,d,d+1,12,13,13,14,15]$ with $d=9,11$. Each further step
adds four to the degree of a one-terminal distinction and eight to that
of a two-terminal distinction. The old root stays nonsticky, and each
old terminal is replaced by $[n+3]+K(1,n+1)$ while other labels shift
by two.

\begin{center}
\wrapped9\hspace{.40cm}\wrapped{11}
\end{center}
\fig{fig:wrap}{Five chords at $n=15$. Moving the end of the chord at 5
from 9 to 11 is invisible through degree eight. The first separating
betas have degree twelve.}

\term{Small cases.} At $n=6$ compare $(1,3)$ with $(1,4)$. At $n=7$
compare $(1,3),(3,5)$ with $(1,5),(3,5)$. At $n=8$ append
$(3,6),(4,6)$ to either $(1,3)$ or $(1,6)$. In each case $\beta_1$
distinguishes at degree four. The last two pairs are cores. These cases
and Propositions~\ref{prop:slide} and~\ref{prop:wrap} complete
Theorem~\ref{thm:main}.

\head{No other cores tie so late}\label{sec:exact}

\begin{proof}[Proof of Theorem~\ref{thm:cores}]
Proposition~\ref{prop:wrap} supplies the pairs. The rows of
Table~\ref{tab:six} have $n-12=0,1,1,2,2,3$ and each step adds $g+e$, which
gives the generating function. Conversely let $X\ne Y$ be cores with the same $n$ and equal $\one$ at
$D=4(k-3)$. A weight with one plain continuation of $b$ blocks is available
when $b\le k-4$. By Lemma~\ref{lem:last} the two last chords agree. Call them
$(y,d)$. Let $p<y$ be the first start at which $X$ and $Y$ differ and $Q$ the
common set of chords starting before $p$, which contains every strict ancestor
of $p$. Write $E_X$ and $E_Y$ for the ends. We use three facts.
\begin{enumerate}
\item The minimum of a list without $n$ is a start on both sides. A sticky
start $s$ whose end differs from that of $s-1$ gives such a list with
minimum $s-1$, by beta. So does $s=y$ if sticky, by delta.
\item Let $c\ge a+3$. Then $K(a,c)\in\one$ exactly when $\epsilon_a$ is
frozen with $E(a)=c$, or $a+1$ is a sticky start with end $c\ne E(a)$.
The list $K(a,a+2)$ can also come from $\delta_{a+1}$ with end $a+3$ or from a
sticky same-end $\gamma_{a+2}$. Every source except $\epsilon_a$ needs a start at
$a+1$, and always $c\le E(a)$.
\item If $a$ is a start of a core with $E(a)\ge a+4$ and $a+1$ is not a start,
then $a+2$ is a start. No chord can end at $a+1$ or $a+2$ without crossing
$(a,E(a))$, and the label $a+2$ is occupied.
\end{enumerate}

\term{The start $p-1$ is present.} Let $C$ be its end. By fact 2 an end
$c<C$ of $p$ is read from $K(p-1,c)$ on both sides. So we may take $(p,C)$ in
$X$ and no start $p$ in $Y$. The gamma marker of step 3 in
Section~\ref{sec:end} would show this chord in $Y$ too. Hence it is
unavailable, $p-1$ is nonsticky, and its ancestors have at least $k-3$ distinct
ends. With $p-1$, $p$ and $y$ they are all of $X$. Thus $Y$ has a start
strictly between $p$ and $y$. By fact 1 $\epsilon_p$ is not frozen in $X$, so $y$
is the same-end child of $p$. By fact 3 $y=p+2$. Then $y-1$ is a start of $Y$
only, contrary to fact 1.

\term{The start $p-1$ is absent and $p$ is a start of $X$ only.} The label
$p$ is occupied in $Y$, so an earlier chord ends at $p-1$ or $p$. It is no
ancestor of any start from $p$ on. By fact 1 $\epsilon_p$ is not frozen in $X$ and
$p$ has a same-end child. If $p+1$ is a start of $X$, then fact 1 makes it that
child and gives $p+1\ne y$. The earlier chord, $p$, $p+1$ and $y$ leave at most $k-4$ ancestors of $p$, so
$\gamma_{p+1}$ is available. But its triple $(p,p+1,p+2)$ needs a start at $p-1$ or
$p$ in $Y$. So $p+1$ is not a start of $X$, and by fact 3 $p+2$ is.

We claim that $p+1$ is a start of $Y$. If $\alpha_p$ is available in $X$, its
triple begins with $p+1$ and forces this. Otherwise $X$ consists of $k-3$
ancestors of $p$, the earlier chord, $p$ and $y=p+2$. Then $Y$ has a start
strictly between $p$ and $y$.

Now consecutive positions alternate. Suppose $x\ge p$ is a start of $U$ only
and $x+1$ of $V$ only, where $\{U,V\}=\{X,Y\}$ and $x-1$ is not a start of $U$.
As before $x$ has a same-end child in $U$, now beyond $x+1$, and $x+2$ is a
start of $U$ by fact 3. Suppose it is also a start of $V$. By fact 1 it is not
$y$ and shares the end of $x+1$ there. The earlier chord, $x+1$, $x+2$ and $y$
leave at most $k-4$ ancestors of $x+1$ in $V$, so $\gamma_{x+2}$ is available with triple
$(x+1,x+2,x+3)$. In $U$ only $\alpha_x$ could supply it, with
$E_U(x)=x+2$. But $E_U(x)\ge x+4$. Hence $x+2$ is a start of $U$ only, and the
hypothesis holds at $x+1$ with $U$ and $V$ exchanged. This never stops,
which is absurd.

\term{Two ends at $p$, after an earlier end.} Now $p$ is a start on both
sides, $p-1$ is absent and $e=E_X(p)<e'=E_Y(p)$. By fact 2 $K(p,e')\notin\one$, so $p$ has a same-end child in $Y$. Suppose first that an earlier
chord ends at $p$. Then $y>p+1$. Otherwise $y$ is the only start after $p$,
so $d=e'$ in $Y$ while $d\le e$ in $X$.

The run of starts $p,p+1,\ldots$ sharing the end of $p$ has the same last
member $q$ on both sides. Otherwise suppose $q$ is in both runs
and $q+1$ in just one. That side contains $p$, $p+1$ and $y$ besides $Q$. So
$Q$ has at most $k-4$ chords other than the earlier one. Hence the run marker
and the frozen alpha used below are available. Each has at most one plain
continuation, with blocks from $Q$ other than the chord ending at $p$. For
alpha the equal-end predecessors in the run are skipped. The marker of step 3 in
Section~\ref{sec:end} occurs on the other side. By the exclusions there it comes from $\delta_q$
with end $q+2$. The other side is therefore $X$, and $\alpha_q$ is frozen and
available in it with triple $(q+1,q+2,q+3)$. In $Y$ this is impossible.
There $q$ has the sticky child $q+1$ and end $e'>q+2$, so $\alpha_q$ is not
frozen, neither row of \eqref{eq:G} fits, and a sticky start at $q+1$ gives no
triple beginning with $q+1$.

By fact 2 $K(q,e')\notin\one$. So $q$ has a nonsticky same-end child $z$ in $Y$.
Suppose $q+1$ is not a start of $Y$. Then $\alpha_q$ is frozen there with
triple $(q+1,e',e'+1)$, which $X$ cannot supply since its chord at $q$ ends at
$e$. So $\alpha_q$ is unavailable and $X$ consists of $k-3$ ancestors of $p$, the
earlier chord, $p$ and $y$. Now $z=y$ and $d=e'>e$, so $y\ge e$ and
$\epsilon_p$ is frozen in $X$. By fact 2 $K(p,e)\in\one$ needs a start at $p+1$
in $Y$. There is none.

Suppose $q+1$ is a start of $Y$. Let $\ell$ be the last of the consecutive
starts $q,q+1,\ldots$ in $Y$. Their ends after $q$ are smaller than $e'$,
since $z$ is the same-end child of $q$. So $\alpha_\ell$ is frozen and
selects $K(q,e')$. If it is available, Lemma~\ref{lem:blocks} puts $(q,e')$ in $X$,
which is false. Hence $Y$ consists of $k-3$ chords selected by $\alpha_\ell$, the
earlier chord, $\ell$ and $z=y$. So $q=p$, $d=e'$ and
$E_Y(p)>E_Y(p+1)>\cdots>E_Y(\ell)$. Each of $p,\ldots,\ell$ is the minimum of a list
without $n$, so these are the starts of $X$ from $p$ to before $y$. In $X$ we
have $y\ge e$. For $j=\ell,\ldots,p+1$ in turn, $\epsilon_j$ of $Y$ and fact 2
give $E_X(j)=E_Y(j)$. Let $f=E_Y(p+1)$. The list $K(p,f)$ is a beta of $Y$.
In $X$ it excludes $e=f$, for then neither of its two sources is frozen. So $e>f$ and
$\epsilon_p$ is frozen in $X$. But $K(p,e)$ has no source in $Y$.

\term{Two ends at $p$, with no earlier end there.} Now $\beta_p$ is frozen
on both sides. Its triple reads the end of $p$, so it is unavailable on
both. The ancestors of $p$ thus have at least $k-3$ distinct ends other than
$e$, and likewise other than $e'$. Besides $p$ and $y$ there is room for one more chord.

If it starts before $p$, then $y$ is the same-end child of $p$ in $Y$, and
$K(p,e)$ gives the same contradiction as for $z=y$ above. Hence $Q$ is a chain of $k-3$ strict enclosures
with ends greater than $e'$. The starts after it are $p<m<y$ in $X$ and $p<m'<y$
in $Y$.

\emph{The chord at $p$ has a same-end child in $X$.} Otherwise $K(p,e)\in\one$
and fact 2 gives $m'=p+1$. If $e=p+2$, then $p+1$ is not a start of $X$, so
$m>p+1$ and $y>p+2$. The source in $Y$ is therefore $\delta_{p+1}$ with end $p+3$.
Then $\epsilon_{p+1}$ is frozen in $Y$ as well, against fact 1. If $e\ge p+3$, then $E_Y(m')=e$.
Hence $y$ is the same-end child of $p$ in $Y$, and $y\ge e$. Now
$\epsilon_{p+1}$ is frozen in $Y$. Facts 1 and 2 give $m=p+1$ with end $e$ in $X$, a same-end child.

\emph{The child is $m$ in $X$ and $y$ in $Y$.} Suppose it is $m'$ in $Y$.
If $y$ is not a same-end child of $m'$ there, then $K(m',e')\in\one$. By fact 1 $m=m'$, and
by fact 2 $E_X(m)\ge e'$. But $m$ is the same-end child of $p$ in $X$ or starts before
that child, so $E_X(m)\le e$. So $d=e'$. In $X$ this gives $d>e$ and $y\ge e$.
The child of $p$ is then $m$, and $\epsilon_m$ is frozen. So $m=m'$, and
$K(m,e)\in\one$ needs a start at $m+1$ in $Y$. But $y\ge e\ge m+2$. So the child is
$y$ in $Y$, with $d=e'>e$, and $m$ in $X$.

\emph{The gaps.} We have $y\ge e$, so $\epsilon_m$ is frozen in $X$. Hence $m=m'$, and
fact 2 gives $E_Y(m)=e$. If $m=p+1$, then $K(p,e)$ is a beta of $Y$ with no source
in $X$. So $m\ge p+2$, and
\[
 X=Q\cup\{(p,e),(m,e),(y,d)\},\qquad Y=Q\cup\{(p,d),(m,e),(y,d)\}.
\]
Full support forces $m=p+2$, $e=p+4$, $y\in\{p+4,p+5,p+6\}$ and $d=y+2$. The
innermost chord of $Q$ starts at $p-2$ and ends at $d+1$ or $d+2$. Each further
one lies one or two labels outside at either end, up to $(1,n-2)$. These are the
pairs of Proposition~\ref{prop:wrap}.
\end{proof}

\head{Exact thresholds through six chords}\label{sec:tables}

The computations below use the full truncated set $\Ft$. Table~\ref{tab:ambient}
allows arbitrary placements with fixed column labels. Table~\ref{tab:cores}
restricts to cores. Both retain the terminal when comparing observations.
No equality test replaces a list by a numerical fingerprint.

\tbl{tab:ambient}{Ambient sizes $n$ for which $T(k,n)$ equals the column heading}
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rccccc@{\quad}r@{}}
\toprule
$k$ & 4 & 8 & 12 & 16 & 20 & Worst\\
\midrule
1 & $n\ge6$ & --- & --- & --- & --- & 4\\
2 & $n\ge7$ & --- & --- & --- & --- & 4\\
3 & $8$--$10$ & $n\ge11$ & --- & --- & --- & 8\\
4 & $9$--$11$ & $12$ & $n\ge13$ & --- & --- & 12\\
5 & $10$--$12$ & $13$ & $14$ & $n\ge15$ & --- & 16\\
6 & $11$--$12$ & $13$--$14$ & $15$ & $16$ & $n\ge17$ & 20\\
\bottomrule
\end{tabular}
\end{center}
The table covers every $n$. At $n=k+4$ there is just one diagram, so $T(k,k+4)=0$.
From $n=k+5$ on there are several, and degree zero fails. For $k\le2$ degree four then
suffices by Theorem~\ref{thm:main}. For $k\ge3$ Theorem~\ref{thm:ties} settles
$n\ge2k+5$, and the smaller sizes were enumerated directly.

\tbl{tab:cores}{Number of distinct $(n,F_{\le D})$ on cores at each cutoff $D$}
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrrrr@{\quad}r@{}}
\toprule
$k$ & Cores & 4 & 8 & 12 & 16 & Least uniform cutoff\\
\midrule
1 & 1 & 1 & 1 & 1 & 1 & 0\\
2 & 9 & 9 & 9 & 9 & 9 & 4\\
3 & 99 & 99 & 99 & 99 & 99 & 4\\
4 & 1,215 & 1,209 & 1,215 & 1,215 & 1,215 & 8\\
5 & 15,957 & 15,686 & 15,933 & 15,957 & 15,957 & 12\\
6 & 219,429 & 211,686 & 218,117 & 219,333 & 219,429 & 16\\
\bottomrule
\end{tabular}
\end{center}
The one-chord core is unique. At four through six chords the last
noninjective columns in Table~\ref{tab:cores} have respectively
6, 24 and 96 doubletons and no larger classes. A comparison of the
actual pairs finds exactly the family of Proposition~\ref{prop:wrap},
as Theorem~\ref{thm:cores} requires.

\subh{Two ways to check the calculation}
For a core, read starts and ends as a balanced word, ordering closes
before opens at a tie. Noncrossing forces last-in, first-out matching.
The first event is at 1. Minimum successive gaps for start--start,
start--end, end--start and end--end are $1,2,0,0$. Full support caps
all gaps at two and puts the final event at $n-2$. These conditions
are sufficient since a matched pair encloses at least one start--end
transition. This gives all 236,710 nonempty cores through six chords.

A separate enumeration at fixed $n$ chooses whole chords without
compression. For $1\le k\le6$ and $k+4\le n\le17$ it checks
2,062,946 diagrams in 63 classes of $(k,n)$, including the form
and count of all 2,510 pairs of Theorem~\ref{thm:ties} in this range.

\head{Checking the inverse}\label{sec:checks}

\subh{Two computations of the same weights}
The first implementation follows Section~\ref{sec:rules} directly.
The second selects the rightmost top chord, splits the
diagram there, and propagates multidegrees through rescaled promotion
\cite[Definition 9.1, Corollary 9.6 and Lemma 9.7]{EL}. It also generates
cores from noncrossing partitions. For a chord $(a,d)$ join $a$ to
$d-1$ on $\{1,\ldots,n-3\}$. A start at $d-1$ would force a crossing, so the components
are stars with edges pointing to the largest element. If two blocks
alternate, the one with smaller maximum has a spoke crossing a spoke
of the other block. Thus the partition is noncrossing. Conversely, replacing each such edge $(a,b)$ by
$(a,b+1)$ gives a diagram. A crossing of edges would give a crossing
of chords, and conversely, since a shifted end cannot be a start.

Omit singleton blocks and let $b_i$ be 1 at each remaining block maximum
and 0 elsewhere. The endpoint pair at a retained position $x_i$ begins
at $x_i+b_i$. Starting at $x_1=1$, the gaps between successive retained
positions range from 1 to $2+b_i-b_{i+1}$ for full support. The last
position is $n-3$. The two enumerations agree on the individual cores
and on every frozen appearance. Only the set of weights reaches the
inverse.

\subh{What the checks exercise}
Across the cores, the repeated-pair correction in Lemma~\ref{lem:blocks}
is used on 49,312 lists. There are 8,692 shared-end contacts with a
sticky left sibling. The recovered signed chains agree with direct
ancestor traversal in all 8,692 cases. In 6,934 cases both appearances
of the ambiguous weight are frozen. In 1,758 the alpha is mutable.
Additional tests include 210 nested examples and selected families up
to 100 chords. These computations check finite cases of the proofs.

Run \code{make check} for the tables, examples and controls, or
\code{make verify} to regenerate all finite results. The checks use
only Python 3.9 or later and its standard library. The file
\code{short\_inverse.py} implements the bounded scan.
\code{decoder.py} gives the full contact test, including the signed chain.

\subh{References}
\begingroup\small
\renewcommand{\section}[2]{}%

\endgroup

\subh{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system
checking work produced by the other. The author designed and directed the research
program.

The finite calculations cover the stated ranges. They do not certify the general
arguments.

The decision to circulate this paper, and the judgment that the process behind it
makes the results worth a referee's time, are the author's. The results are
offered as proof candidates pending external review. No priority claim is made.\par}
\end{document}